\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,txfonts,indentfirst}
\usepackage[a4paper,textwidth=15cm,textheight=24.5cm,headheight=14pt,headsep=18pt]{geometry}
\usepackage{xcolor}
\definecolor{navy}{RGB}{15,57,152}
\usepackage[hyperfootnotes=false]{hyperref}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=navy,urlcolor=navy,linktoc=all,
pdftitle={Infinite quadratic variation of ergodic averages of indicators},
pdfsubject={Polynomial times, diffuse weights and strong ergodicity}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}

\newcommand{\ind}{\mathbf 1}
\newcommand{\nn}[1]{\left\|#1\right\|}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\N}{\mathbb N}
\allowdisplaybreaks[1]
\title{\bfseries Infinite quadratic variation\\ of ergodic averages of indicators}
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\hypersetup{pdfauthor={Ziming Wang}}
\begin{document}
\maketitle
\vspace{-2.6em}
\begingroup
\renewcommand{\thefootnote}{}
\endgroup

\begin{abstract}
In every invertible aperiodic probability system, a generic set of any prescribed measure
in $(0,1)$ has an indicator whose polynomial ergodic averages have infinite quadratic
variation almost everywhere. One set works for all nonconstant integer-valued polynomials
and any prescribed countable family of infinite sets of averaging lengths. This proves
the strengthening suggested by Krause, Mirek and Tao \cite[Remark~12.3]{KMT}.
We extend the result to diffuse complex weights on free amenable actions under a
finite-dimensional representation hypothesis. For ergodic actions on nonatomic spaces,
we also characterize strong ergodicity by the existence of a mean ergodic sequence
of finitely supported probabilities giving finite quadratic variation almost everywhere on indicators.
\end{abstract}

\begingroup
\small
\linespread{0.94}\selectfont
\tableofcontents
\endgroup

\section{Introduction}
\subsection{Background and motivation}
How much can the frequency of visits to a measurable set fluctuate before it settles
down? Consider a probability preserving invertible transformation $T$ of $(X,\mu)$,
a nonconstant integer-valued polynomial $P$ and the averages
$$
M_N^P f(x)=\frac1N\sum_{n=1}^N f(T^{P(n)}x).
$$
By Bourgain's pointwise theorem \cite[Theorems~1 and~2]{Bo}, these averages
converge almost everywhere for every bounded $f$. To measure fluctuations along an
infinite set $I\subset\N=\{1,2,\ldots\}$, define
\begin{equation}\label{vdef}
V^r(a_n:n\in I)=
\sup_{\substack{n_0<\cdots<n_l\\ n_i\in I}}
\left(\sum_{i=1}^l |a_{n_i}-a_{n_{i-1}}|^r\right)^{1/r},\quad 1\le r<\infty.
\end{equation}
We use the same homogeneous seminorm on finite lists, with value zero on a singleton.
For $a_n=M_n^P f(x)$ the partition may depend on $x$. The case $r=1$ gives total
variation. We study the case $r=2$.

For $P(n)=n^2$, Krause \cite[Theorem~1.7]{Kr} proved $L^2$ unboundedness of
quadratic variation. Krause, Mirek and Tao \cite[Proposition~12.1]{KMT}
answered \cite[Conjecture~1]{Kr} in the following form. For every nonconstant
$P\in\Z[n]$, every infinite $I$ and every $0<p\le\infty$, the $L^p$ norm of
$V^2(M_N^P f:N\in I)$ can be arbitrarily large with $\|f\|_\infty\le1$,
allowing the system to vary. Adding a maximal term to \eqref{vdef} changes these
variations by at most one. Their argument realizes finite martingales on tori
and uses the dyadic example of Jones and Wang \cite[Proposition~8.1]{JW}.

In \cite[Remark~12.3]{KMT} the authors explain how to fix one system and
suggest that a single $f\in L^2$ might have infinite quadratic variation almost
everywhere. The large norms alone do not control the probability of large variation.
Nevertheless, their construction gives enough information to obtain such an $f$
by a short argument on a product system. We give the details in
Section~\ref{sec:product}. Our main question is whether the same divergence can
be realized by an indicator of prescribed measure in a given system.

A related result of Mondal, Rosenblatt and Wierdl \cite{MRW} gives generic
$L^1$ functions whose ordinary ergodic averages along a prescribed subsequence
cross their mean infinitely often in both directions almost everywhere.
Such crossings can have small amplitudes. For instance $(-1)^n/n$ changes sign
at each step and has finite quadratic variation by \eqref{perturb} below.

\subsection{Main results}
Throughout the paper we work with probability preserving actions on standard
probability spaces. An integer-valued polynomial takes integer values at the integers.
It has rational coefficients by interpolation.
We identify sets that agree almost everywhere and give the measure algebra
the metric $\mu(E\mathbin{\triangle}F)$. For $0<a<1$ let $\mathcal A_a$
denote its closed subspace of sets of measure $a$. A property is generic if
it holds on a dense $G_\delta$ set in the specified space.

\begin{theorem}\label{poly}
Let $T$ be an invertible aperiodic transformation. Fix $0<a<1$ and a
countable family $\mathcal I$ of infinite subsets of $\N$.
For generic $E\in\mathcal A_a$, on one set of full measure one has
\begin{equation}\label{polyvar}
 V^2\left(\frac1N\sum_{n=1}^N\ind_E(T^{P(n)}x):N\in I\right)=\infty
\end{equation}
for all nonconstant integer-valued polynomials $P$ and all $I\in\mathcal I$.
\end{theorem}

Here aperiodicity means that for every $n\ne0$ the fixed points of $T^n$
have measure zero. There are only countably many integer-valued polynomials.
The family $\mathcal I$ must be chosen before the indicator. Every bounded numerical
sequence admits a subsequence of finite total variation, obtained by approaching a
cluster point at a geometric rate.

Two restrictions can be seen already for ordinary averages. On a periodic orbit
the averages differ from the period mean by $O_x(N^{-1})$ and have finite quadratic
variation by \eqref{perturb}. Also, a set of measure zero or one gives constant
averages almost everywhere.

We use right actions $x\mapsto xg$ of a countably infinite group $\Gamma$.
For finitely supported complex weights $\nu$ on $\Gamma$, write
$$
          A_\nu f(x)=\sum_{g\in\Gamma}\nu(g) f(xg).
$$
Call a sequence of such weights diffuse if
\begin{equation}\label{diff}
      \sup_n\nn{\nu_n}_1<\infty,\quad \nn{\nu_n}_2\to0 .
\end{equation}
For probabilities the second condition is equivalent to the largest atom
tending to zero. We use amenability in the F{\o}lner form. Given any finite
$K\subset\Gamma$ and $\epsilon>0$, there is a finite nonempty $D$ with
$|gD\mathbin{\triangle}D|<\epsilon |D|$ for every $g\in K$. Essential
freeness means that almost every point has trivial stabilizer.

\begin{theorem}\label{amen}
Let $\Gamma$ be amenable and let its action be essentially free.
Consider a diffuse sequence for which there is a finite-dimensional
unitary representation $\pi$ of $\Gamma$ with
\begin{equation}\label{rep}
        \limsup_n\nn{\sum_g\nu_n(g)\pi(g)}_{\mathrm{op}}>0 .
\end{equation}
For each $0<a<1$, generic $E\in\mathcal A_a$ satisfy
$$
                 V^2(A_{\nu_n}\ind_E(x):n\ge1)=\infty
                     \quad\text{for almost every }x .
$$
The conclusion holds simultaneously for any prescribed countable family
of such sequences. More generally, let $\mathcal D$ be a finite measurable partition
into sets of positive measure, and let $0<a_D<1$ for each cell $D$. The same
conclusion holds generically in the closed subspace defined by
$\mu(E\cap D)=a_D\mu(D)$ for every $D$.
\end{theorem}

For probabilities the trivial representation gives \eqref{rep}. In particular,
take $\Gamma=\Z$, $xg=T^g x$ and
$\nu_N=N^{-1}\sum_{n=1}^N\delta_{P(n)}$. Aperiodicity gives essential freeness,
and $\|\nu_N\|_2^2\le\|\nu_N\|_\infty\le\deg(P)/N$ by the root bound. Enumerate
each $I$ increasingly and apply Theorem~\ref{amen} to the countably many resulting
sequences. This proves Theorem~\ref{poly}.

For complex weights cancellation matters. Section~\ref{sec:phase} uses nontrivial
characters to verify \eqref{rep}. To see why some hypothesis is needed even when
$\|\nu_n\|_1=1$, consider the Rudin--Shapiro recursion \cite{Ru}
$$
p_0=q_0=1,\quad p_{j+1}(z)=p_j(z)+z^{2^j}q_j(z),\quad
q_{j+1}(z)=p_j(z)-z^{2^j}q_j(z).
$$
Disjoint coefficient ranges give signs on $0,\ldots,2^j-1$ in both polynomials,
and the parallelogram identity gives $|p_j|^2+|q_j|^2=2^{j+1}$ on the unit circle.
Let $\nu_j$ be the coefficients of $2^{-j}p_j$ on $\Z$. Then
$\|\nu_j\|_1=1$, $\|\nu_j\|_2=2^{-j/2}$, and the spectral theorem applied to the
unitary shift gives $\|A_{\nu_j}\|_{2\to2}\le 2^{(1-j)/2}$ on any system.
Consequently $\sum_j |A_{\nu_j}f|$ belongs to $L^2$ for each $f\in L^2$,
so even total variation is finite almost everywhere. The same bound for
$\pi(1)$ shows that \eqref{rep} fails for every finite-dimensional unitary $\pi$.

For an ergodic action, strong ergodicity means that
$\mu(E_n)(1-\mu(E_n))\to0$ whenever
$\mu(E_n g\mathbin{\triangle} E_n)\to0$ for every $g\in\Gamma$.
We call a sequence of finitely supported probabilities mean ergodic if
$A_{\nu_n} f\to\int f\,d\mu$ in $L^2$ for every $f\in L^2$.

\begin{theorem}\label{strong}
Let an ergodic action of a countable group on a nonatomic probability
space be given, and fix $0<a<1$. The following are equivalent.
\begin{enumerate}
\item The action is strongly ergodic.
\item There is a mean ergodic sequence for which every bounded function
has finite total variation of its averages almost everywhere. The exceptional
null set may depend on the function.
\item There is a mean ergodic sequence for which the sets $E\in\mathcal A_a$
having finite quadratic variation of their averages on a set of positive
measure form a nonmeager family.
\end{enumerate}
If the action is not strongly ergodic, every prescribed countable collection
of mean ergodic sequences gives infinite quadratic variation almost
everywhere on a common generic subset of $\mathcal A_a$.
\end{theorem}

Theorem~\ref{strong} assumes neither freeness nor amenability. Its condition
on the averages differs from \eqref{diff}. Even ergodic systems may have
rational eigenvalues on which polynomial averages fail to converge to the
mean. We prove the divergence assertion more generally when the averages
have a subsequence converging strongly to a compact operator on $L^2$.
The proof realizes a reverse martingale within the action. Its later coordinates are
almost invariant under each previously chosen average, while compactness allows the
earlier coordinates to be averaged out.
For other characterizations of strong ergodicity, including asymptotic
expansion in measure, see Li, Vigolo and Zhang~\cite{LVZ}.

\subsection{Organization}
Section~\ref{sec:finite} gives two finite probabilistic lemmas.
Sections~\ref{sec:free} and~\ref{sec:proofstrong} prove the two group
theorems, using approximate independence and asymptotically invariant sets,
respectively. Section~\ref{sec:phase} gives a common dense set of phases
of Hausdorff dimension zero on which quadratic variation diverges.

\subsection{Notation}
We use the following conventions.
\begin{itemize}
\item The symbols $\E$ and $\Prob$ refer to auxiliary probability spaces. We use
counting measure for sequence norms on a group and normalized Haar measure on
$\T=\R/\Z$. Write $e(t)=\exp(2\pi i t)$ and $\Pi f=\int f\,d\mu$ as a constant.
\item If $u,v$ are indexed by $0,\ldots,L$, the triangle inequality gives
\begin{equation}\label{perturb}
|V^2(u)-V^2(v)|\le V^2(u-v)
\le2\left(\sum_{j=0}^L|u_j-v_j|^2\right)^{1/2}.
\end{equation}
Indeed every selected endpoint occurs in at most two increments.
\item We write $A\lesssim_d B$ if $A\le C_dB$ with a constant depending only on
$d$. Such constants may change from line to line.
\end{itemize}

\section{Finite averages with large variation}\label{sec:finite}
\subsection{Reverse martingales}

\begin{lemma}\label{mart}
Given $H>0$ and $\delta>0$, one can choose $L$ and independent centered
real Gaussian variables $Z_1,\ldots,Z_L$ of variance $1/L$ so that
$$
 \Prob\left\{ V^2\left(e^{-j/(2L)}\sin\left(\sum_{k>j} Z_k\right):
                     0\le j\le L\right)>H\right\}>1-\delta.
$$
The variables inside the variation are the conditional expectations
of $\sin(\sum_k Z_k)$ given the last $L-j$ variables. The same conclusion
for the conditional expectations holds with independent finite-valued
variables in place of the Gaussian variables.
\end{lemma}

\begin{proof}
Let $B_t$ be standard Brownian motion on $[0,1]$ and let $W$ be the
supremum of the sums of squared increments over partitions obtained by
recursively bisecting intervals, allowing all finite binary trees.
The supremum is measurable since the trees are countable. Splitting first at $1/2$
or keeping the entire interval, Brownian scaling and independent increments give
$$
 W=\max\{B_1^2,(W_1+W_2)/2\},
$$
where $W_1,W_2$ are independent copies of $W$ formed from the two halves.
Thus $\Prob(W<\infty)$ equals its square. If $W$ were finite almost surely,
then, by first splitting to depth $n$, it would dominate the mean of $2^n$
independent copies of $W\wedge b$ for each $b>0$. For any $u<\E(W\wedge b)$, the probability of $\{W<u\}$ is bounded by
the probability that this mean is below $u$, which tends to zero by the weak law.
Thus $W\ge\E(W\wedge b)$ almost surely for every positive integer $b$.
Monotone convergence gives $W\ge\E W$. Under the finiteness assumption this forces
$\E W<\infty$ and then $W=\E W$ almost surely, contradicting the unbounded support
of $B_1^2\le W$. Hence $W=\infty$ almost surely.

By scaling the same conclusion holds simultaneously on each interval
$[0,2^{-k}]$. On one such interval $|B_t|\le1/2$ by continuity at zero.
There the sine is bi-Lipschitz on the range, and multiplication by
$e^{-(1-t)/2}$ preserves infinite variation, since the reciprocal has
bounded variation and the path is bounded. Consequently the variation of
$e^{-(1-t)/2}\sin B_t$ on full dyadic grids, with the supremum taken over
all subpartitions, tends to infinity almost
surely. Take $L$ to be a sufficiently large power of two and number the
increments in reverse order. This proves the probability estimate.
The conditional expectation formula follows from the characteristic
function of the Gaussian law.

For fixed $L$, use symmetric truncations and odd rounding maps on
finite meshes so that each increment is approximated in $L^2$.
The rounded variables are centered. Rescaling each to variance $1/L$
preserves convergence since the rescaling factors tend to one.
The sum of the $L^1$ errors tends to zero, and so does the $L^1$ error
in the sine of the sum. Conditioning on the original last variables
or on their rounded values gives the same result for the rounded function
by independence. Thus each of the finitely many conditional expectations
converges in $L^1$, which suffices by \eqref{perturb} and the strict
probability inequality.
\end{proof}

\subsection{A single function on a product system}\label{sec:product}

Here is the consequence of the torus construction in \cite[pp.~1090--1092]{KMT}.
Fix $P$ and $I$ as in Theorem~\ref{poly}. On $\T^L$ realize each finite-valued
variable of Lemma~\ref{mart} as a step function of one coordinate by cutting
$[0,1)$ into intervals of the required lengths. Let $f$ be the sine of their sum
and let $E_j$ integrate out the first $j$ coordinates. Then $(E_j f)_{j=0}^L$
has the conditional expectation law in the lemma, including the two endpoints.

For any $\varepsilon>0$ we can choose $N_0<\cdots<N_L$ in $I$ and a rotation
$T x=x+\alpha$ such that
$$
\max_{0\le j\le L}\|M_{N_j}^P f-E_j f\|_2<\varepsilon .
$$
By $L^2$ contractivity it suffices to approximate $f$ by one trigonometric
polynomial and obtain arbitrarily small errors on its finitely many characters.
Choose in the order $N_0,\alpha_1,N_1,\ldots,\alpha_L,N_L$, keeping
$1,\alpha_1,\ldots,\alpha_j$ rationally independent. When choosing $N_j$, ignore
the remaining coordinates. A character whose frequency $h$ vanishes on the first
$j$ coordinates is unchanged. Otherwise the polynomial
$P(n)\sum_{i\le j}h_i\alpha_i$ has irrational leading coefficient, so its exponential
mean tends to zero by \eqref{inverse} below. Indeed a fixed positive lower bound
on a subsequence would force one bounded denominator to recur and make that
coefficient rational. These limits agree with $E_j$ on each character.
Each subsequent $\alpha_k$ can be taken so small that the additional error on
all previously selected finite averages is below a prescribed tolerance divided by
$L$. This proves the approximation without any continuity assumption on $f$.

Apply Lemma~\ref{mart} with threshold $j2^{3j}+1$ and error $2^{-j-1}$
for each $j\ge1$. By \eqref{perturb} the $L^2$ error of the finite variation
is at most $2\sqrt{L+1}\,\varepsilon$. Choosing $\varepsilon$ sufficiently small
gives a system $X_j$, a function $|f_j|\le1$ and a finite $I_j\subset I$ with
$$
\mu_j\{V^2(M_N^P f_j:N\in I_j)>j2^{3j}\}>1-2^{-j}.
$$
On the product of these systems consider $f_t=\sum_{j\ge1}2^{-j}t_j f_j$,
where $t_j$ are independent uniform parameters in $[0,1]$ and $f_j$ reads only
coordinate $j$. The sum converges uniformly. At a point good for the $j$th test,
fix the other parameters. If two values of $t_j$ both give variation at most $j$
on $I_j$, the variation of the difference is at most $2j$. Thus their distance is
at most $2^{1-2j}$. The joint failure probability is bounded by
$2^{-j}+2^{1-2j}$. Borel--Cantelli followed by Fubini gives a deterministic $t$
for which the variation on $I$ is infinite almost everywhere. The function
$f_t$ is bounded, but this argument chooses its underlying system.

\subsection{An observable of independent labels}
On a product probability space take independent identically distributed
labels $(\omega_g)_{g\in\Gamma}$, one per group element. Each label
may have several independent coordinates. For a real function $F$ of
finitely many labels let $F_g$ be obtained by replacing every index $h$
by $gh$. We write $o$ for the identity of $\Gamma$.

\begin{lemma}\label{pattern}
Under \eqref{diff} and \eqref{rep}, if $\Gamma$ is amenable, then for
every $H,\delta>0$ there are $n_0<\cdots<n_L$ and a real function $F$
of finitely many labels such that $|F|\le1$, $\E F=0$ and
\begin{equation}\label{patternprob}
 \Prob\left\{V^2\left(\sum_g\nu_{n_j}(g)F_g:0\le j\le L\right)>H\right\}
                  >1-\delta .
\end{equation}
We may require $\max_j\nn{\nu_{n_j}}_2$ to be smaller than any prescribed
positive number depending on $L$.
\end{lemma}

\begin{proof}
Replace the unitary representation by its real orthogonal representation
$\rho$ on the underlying real space. For some pair of indices $i,j$ we have
$\limsup_n|\sum_g\nu_n(g)\rho(g)_{ij}|>0$. Indeed, each entry of $\pi(g)$
is a fixed complex linear combination of the real entries of $\rho(g)$.
The weighted sums of these entries need not be real.
Taking $v$ to be the $j$th real unit coordinate vector, we can pass to a
subsequence by the uniform $\ell^1$ bound so that
$$
          b_n=\sum_g\nu_n(g)\rho(g)v\longrightarrow b\ne0 .
$$
The vectors $b_n$ may be complex. In a pairing with a real vector we
extend the Euclidean dot product by linearity. For a uniform real unit vector
$U$, the event $U\cdot b=0$ has probability zero, also in dimension one.
Choose $c>0$ with $\Prob(|U\cdot b|<c)<\delta/4$.
Take $L$ from Lemma~\ref{mart} with threshold $(H+2)/c$ and error
$\delta/4$. Write $C=\sup_n\|\nu_n\|_1$. Before choosing the indices,
fix $\eta>0$ so small that $4(L+1)(2C+2)^2\eta^2<\delta/4$.
We will approximate the reverse martingale at each level in $L^2$ to within
$(2C+2)\eta$, after multiplication by the same random scalar $U\cdot b$.

For independent scalar standard normal labels $\xi_{k,h}$ define
$$
 Z_{k,g}=(L|D_k|)^{-1/2}\sum_{h\in D_k}\xi_{k,gh},
          \quad 1\le k\le L .
$$
Here the $D_k$ are nonempty finite sets to be chosen. In particular
the $Z_{k,o}$ have the law required by Lemma~\ref{mart}. For any finite
set of $g$ we can make
\begin{equation}\label{slow}
       \nn{Z_{k,g}-Z_{k,o}}_2^2
         =\frac{|gD_k\mathbin{\triangle}D_k|}{L|D_k|}
\end{equation}
as small as desired by the F{\o}lner property.

We choose the lengths and sets in the order
$n_0,D_1,n_1,\ldots,D_L,n_L$.
After choosing $n_{k-1}$, choose $D_k$ so that the $L^2$ norm in
\eqref{slow} is below $\eta/L$ on the supports of all previously
selected weights. When selecting $n_j$, the sets through $D_j$ are fixed.
Write
$$
       S_j=\sum_{k>j}Z_{k,o},\quad B_{j,g}=\sum_{k\le j}Z_{k,g}.
$$
Conditionally on the later coordinates, $\sin(B_{j,g}+S_j)$ has mean
$e^{-j/(2L)}\sin S_j$. This statement only needs independence of the
later labels, so their sets can be chosen subsequently.

After subtracting this conditional mean, the quantities at $g,g'$ are conditionally
independent unless $g'\in g D D^{-1}$, where $D=\{o\}\cup\bigcup_{k\le j}D_k$.
Consider first an auxiliary uniform unit vector $U$ independent of all
scalar labels, and condition also on $U$. The difference
$$
 \sum_g \nu_{n_j}(g)(U\cdot\rho(g)v)
      \left(\sin(B_{j,g}+S_j)-e^{-j/(2L)}\sin S_j\right)
$$
has conditional second moment at most
$4|D D^{-1}|\nn{\nu_{n_j}}_2^2$. Indeed, for each $h\in D D^{-1}$,
Cauchy--Schwarz gives
$$
              \sum_g|\nu_{n_j}(g)\nu_{n_j}(gh)|\le\nn{\nu_{n_j}}_2^2.
$$
By diffuseness choose $n_j$ to make $4|DD^{-1}|\|\nu_{n_j}\|_2^2<\eta^2$,
with $\nn{b_{n_j}-b}<\eta$ and any additional smallness of the weight
norm required in the lemma. The bound holds for every later choice of
the sets.

It remains to obtain the common vector $U$ by translating a single
function of labels. Take independent standard real Gaussian vectors $Y_h$
in the representation space, independent of the scalar labels. For a
nonempty finite set $D_*$ define
$$
   W_g=|D_*|^{-1/2}\sum_{h\in D_*}\rho(h)Y_{gh},
   \quad U_g=W_g/|W_g|,\quad U=U_o .
$$
Define the ratio as any unit vector when the denominator vanishes.
Each $W_g$ is standard Gaussian. After the change of index $u=gh$,
$\rho(g)W_g$ and $W_o$ use identical summands on the intersection of
$gD_*$ and $D_*$. Hence
$$
  \E|\rho(g)W_g-W_o|^2
      =\dim(\rho)\,|gD_*\mathbin{\triangle}D_*|/|D_*|.
$$
Choose $D_*$ by the F{\o}lner property on the union of the supports of
the selected weights. We can ensure $\nn{\rho(g)U_g-U}_2<\eta$ there. Indeed, on $\{|W_o|\ge u\}$ the difference after normalization is
at most $2|\rho(g)W_g-W_o|/u$, while on the complement it is at most two.
First take $u$ small using the standard Gaussian law of $W_o$, then take
$D_*$ sufficiently invariant. The vector
$U$ is uniform and independent of the scalar labels as required above.

Take $F_g=(U_g\cdot v)\sin(\sum_{k=1}^L Z_{k,g})$. This is a translate
of $F_o$ and has mean zero. The $L^2$ distance
between $\sum_g\nu_{n_j}(g)F_g$ and
$(U\cdot b)e^{-j/(2L)}\sin S_j$ is at most $(2C+2)\eta$.
The replacements of the unit vectors and the later scalar variables each
cost at most $C\eta$ by \eqref{slow} and the Lipschitz bound for sine.
The conditional second moment and the limit of $b_{n_j}$ account for the
other two errors. By \eqref{perturb}, the choice of $\eta$ bounds the second moment
of the variation of the errors by $\delta/4$. The choices of $c$ and $L$ now give
\eqref{patternprob}.
\end{proof}

\section{Indicators on free actions}\label{sec:free}
\subsection{A density criterion}

For bounded averaging operators $A_n$ that act continuously on $L^2$, set
$$
 \mathcal U(H,\delta)=
 \bigcup_{L\ge1}
 \{E\in\mathcal A_a:\mu(V^2(A_n\ind_E:1\le n\le L)>H)>1-\delta\}.
$$
These sets are open. Indeed, convergence in the measure algebra gives
$L^2$ convergence of the indicators and then convergence in measure of any
finite variation by \eqref{perturb}. The measure of a strict superlevel
set is lower semicontinuous under this convergence. In fact, given any subsequence we may pass to a further subsequence
converging almost everywhere and use Fatou's lemma for strict superlevel sets.
The space is complete since it is a closed subset of $L^1$ under
$E\mapsto \ind_E$. To prove generic almost everywhere divergence it suffices
by the Baire category theorem to show density
of $\mathcal U(H,\delta)$ for each positive integer $H$ and every
$\delta\in(0,1)$. One takes the intersection for all $H$ and all
$\delta=1/k$, $k\ge2$. A finite subsequence witnessing a strict
inequality suffices, since adding indices cannot decrease the variation.

\subsection{Random changes on a small set}
We prove Theorem~\ref{amen} with the additional option of prescribing
finitely many local measures. Let $\mathcal D$ be a finite measurable
partition into sets of positive measure and choose $0<a_D<1$ for each
$D\in\mathcal D$. Write $a(x)=a_D$ on $D$. We work in the closed
subspace specified by $\mu(E\cap D)=a_D\mu(D)$ for every $D$.
The case of a single cell gives the original statement. The density
criterion above applies without change in this subspace.

Fix $E_0$ in it, a radius $r>0$, a threshold $H\ge1$ and $0<\delta<1$.
The space is nonatomic since a free action of an infinite group on a
standard probability space cannot have an atom. Choose
$0<\lambda<\min(r/2,1)$, set $\gamma=\min_D\min(a_D,1-a_D)/2$,
and fix $0<\tau<\delta/20$.

First work with independent labels on the group. Let $u_g\in\{0,1\}$
and $\alpha_g\in[2\gamma,1-2\gamma]$ be arbitrary deterministic data.
Choose the pattern of Lemma~\ref{pattern} with probability error $\tau$
and threshold $B>2(H+2)/(\lambda\gamma\tau)$. With $t$ uniform on
$[0,1]$, independent of the pattern, set
\begin{equation}\label{change}
      p_g=(1-\lambda)u_g+\lambda(\alpha_g+t\gamma F_g),\quad
      U_g=\ind_{\{R_g\le p_g\}},
\end{equation}
where the $R_g$ are fresh independent uniform variables on $[0,1]$.
The probabilities lie in $[0,1]$ and $\Prob(U_g\ne u_g\mid t)\le\lambda$.

On the selected list of indices, the averages of $p_g$ form a vector
$x+t\lambda\gamma y$, where $x$ is independent of $t$ and
$y_j=\sum_g\nu_{n_j}(g)F_g$. If $V^2(y)>B$, any two values of $t$
for which $V^2(x+t\lambda\gamma y)\le H+2$ differ by at most
$2(H+2)/(\lambda\gamma B)<\tau$, by the triangle inequality.
The probability of small variation is at most $2\tau$, including
the failure probability of the pattern. Given
$t$ and the pattern, the errors $U_g-p_g$ are independent centered
variables with variance at most one. Hence
$$
 \E\sum_{j=0}^L\left|\sum_g\nu_{n_j}(g)(U_g-p_g)\right|^2
                  \le\sum_{j=0}^L\nn{\nu_{n_j}}_2^2.
$$
When selecting the indices in Lemma~\ref{pattern}, impose
$\|\nu_{n_j}\|_2^2<\tau/(4(L+1))$ for each $j$. Then the right hand side
is below $\tau/4$. It follows from \eqref{perturb} that
\begin{equation}\label{anyinput}
 \Prob\left\{V^2\left(\sum_g\nu_{n_j}(g)U_g:0\le j\le L\right)
                                                  \le H+1\right\}<3\tau .
\end{equation}
The bound is uniform over the original arrays $u$ and $\alpha$.

\subsection{Transferring the finite construction}

We give the finite labeling argument since the measure of the new set
must be controlled as well. This method is related to the approximation
of Bernoulli actions by free actions of Ab\'ert and Weiss~\cite{AW}.
Let $K$ be a finite set containing $o$, all the supports in
\eqref{anyinput}, and all label indices needed to compute the corresponding
patterns and the pattern at $o$. Take finite measurable partitions
$\mathcal P_l$ that refine one another and separate points on a conull
set. We can take this set invariant since the group is countable.
For almost every $x$ the points $xk$, $k\in K$, eventually lie in
distinct atoms by freeness. For almost every $(x,y)$ all $2|K|$ points
$xk,yk$ eventually lie in distinct atoms as well, by nonatomicity.

Assign independent labels, including the uniform coordinates, to the
atoms of $\mathcal P_l$. Use one common random $t$ for the whole
space. At $x$ apply \eqref{change} at the identity to the data
$\ind_{E_0}(x)$ and $a(x)$, reading the label for $h$ at the atom containing $xh$.
Denote the resulting measurable set by $E_l$. Evaluating at $xg$ reads
the original label positions $xgh$, as required by the convention in
Lemma~\ref{pattern}. For points with distinct atoms the joint law at the
chosen translates is exactly the one used in \eqref{anyinput}, with
$u_g=\ind_{E_0}(xg)$ and $\alpha_g=a(xg)$. By integration, the expected measure where
$V^2(A_{\nu_{n_j}}\ind_{E_l}:0\le j\le L)\le H+1$ is at most
$3\tau+o(1)$ as $l\to\infty$.

Conditionally on $t$, the expected measure of $E_l\cap D$ tends uniformly
to $(1-\lambda)\mu(E_0\cap D)+\lambda a_D\mu(D)=a_D\mu(D)$, since
$\E F=0$. The expected distance from $E_0$ is at most $\lambda+o(1)$.
All these conditional variances tend uniformly to zero.
Indeed, in the double integral of the covariance of the two membership
indicators, or of the two indicators of a change, the integrand vanishes
on the pairs with distinct atoms and is bounded by one everywhere.
The exceptional pair measure tends to zero by dominated convergence.
Fix $\xi>0$. Chebyshev's inequality now shows that the first two requirements
below hold with probability tending to one since $\lambda<r/2$. By Markov's
inequality the probability that the last requirement fails is at most
$(6\tau+o(1))/\delta<1/2$ for large $l$. Thus we can choose a realization with
$$
 \begin{aligned}
 &\sum_{D\in\mathcal D}|\mu(E_l\cap D)-a_D\mu(D)|<\xi,
 \quad \mu(E_l\mathbin{\triangle}E_0)<r/2,\\
 &\mu\{V^2(A_{\nu_{n_j}}\ind_{E_l}:0\le j\le L)\le H+1\}<\delta/2.
\end{aligned}
$$

Within each cell add or remove a set of the required measure to obtain
$E$ with all local measures exact. The total change is below $\xi$.
The $L^1$ norm of the variation of the change in the
selected averages is at most $2(L+1)C\xi$, with $C=\sup_n\nn{\nu_n}_1$.
We choose $\xi<r/2$ beforehand so small that this is less than $\delta/2$.
Then $E\in\mathcal U(H,\delta)$ and $\mu(E\mathbin{\triangle}E_0)<r$.
This proves density. Countable intersection proves Theorem~\ref{amen},
including its simultaneous form.

\section{Strong ergodicity and variation}\label{sec:proofstrong}
\subsection{A summable subsequence}

Suppose the action is strongly ergodic. The first direction can also be obtained from the weak conductance
and weak Poincar\'e criteria of Andrieu, Lee, Power and Wang \cite{ALPW}.
We explain the connection and give a direct proof to record precisely the uniformity
used here.

Fix a symmetric probability $\nu$ giving positive mass to every group
element, and let $P=(I+A_\nu)/2$, allowing infinite support here. For example, symmetrize any probability
assigning strictly positive mass to every element.
The operator $P$ is self-adjoint with spectrum in $[0,1]$. For every measurable $E$,
$$
\int_E P\ind_{X\setminus E}\,d\mu
=\frac14\sum_g\nu(g)\mu(Eg\mathbin{\triangle}E).
$$
This follows by invariance of $\mu$ and equality of the measures of the two
sides of the symmetric difference. If this expression tended to zero on a sequence
with measures bounded away from zero and one, each symmetric difference would tend
to zero, contradicting strong ergodicity. This gives a positive weak conductance
profile, and $P$ stays at the current point with probability at least $1/2$.
The resulting convergence on functions of bounded oscillation is
\begin{equation}\label{mix}
               \nn{P^n-\Pi}_{L^\infty\to L^2}\to0 .
\end{equation}
Otherwise, along a subsequence take real $|f_n|\le1$ with
$h_n=P^n f_n-\Pi f_n$ bounded below in $L^2$ norm. It suffices to take
real functions by separating the real and imaginary parts. By the spectral
theorem, writing $U_g h(x)=h(xg)$, we have
$$
 \frac14\sum_g\nu(g)\nn{U_g h_n-h_n}_2^2
 =\langle (I-P)h_n,h_n\rangle
 \le\sup_{0\le t\le1}(1-t)t^{2n}\to0 .
$$
Let $E_{n,t}=\{h_n>t\}$. Integrating the weighted sum of the measures of
the symmetric differences of $E_{n,t}$ and its translates over
$-2<t<2$ gives $\sum_g\nu(g)\nn{U_g h_n-h_n}_1=o(1)$. On the other hand,
$$
 \int_{-2}^2\mu(E_{n,t})(1-\mu(E_{n,t}))\,dt
 =\tfrac12\iint |h_n(x)-h_n(y)|\,d\mu(x)\,d\mu(y)
 \ge\tfrac14\nn{h_n}_2^2 ,
$$
since $|h_n|\le2$ and $h_n$ has mean zero. If $\|h_n\|_2\ge c>0$, the set of thresholds with
$\mu(E_{n,t})(1-\mu(E_{n,t}))\ge c^2/32$ has length at least $c^2/2$,
using the upper bound $1/4$ on the integrand. On this set choose a threshold
where the weighted symmetric difference is at most its average there, which
tends to zero. Full support of $\nu$ then gives asymptotic invariance for each
$g$, contradicting strong ergodicity. This proves \eqref{mix}.

Choose powers with the norms in \eqref{mix} at most $2^{-j}$. Transfer
all but a finite part of the support of each corresponding probability
to the identity, moving mass at most $2^{-j-1}$. For the resulting
operators $A_j$, we have $\sum_j\nn{A_j-\Pi}_{L^\infty\to L^2}<\infty$.
They converge strongly to $\Pi$ on $L^2$ by density and contractivity.
The total variation on bounded $f$ is at most
$2\sum_j|(A_j-\Pi)f|$, which belongs to $L^2$. This proves
(i) implies (ii) in Theorem~\ref{strong}, and (ii) implies (iii) by
the Baire category theorem.

\subsection{Finite labels in a non-strongly ergodic action}

Suppose now that the action is ergodic on a nonatomic space and fails
to be strongly ergodic. We will use the following version of the asymptotically invariant
set construction, related to Schmidt's lemma as recorded
in~\cite{AW}.

\begin{lemma}\label{simulation}
Let $\mathcal P$ be a finite partition, $D$ a finite subset of the group,
$K$ a compact operator on $L^2$ and $\eta>0$. For any probability law
$(p_s)$ on a finite alphabet there is a label $\xi$ with that law,
independent of $\mathcal P$, such that
\begin{equation}\label{sim}
 \begin{aligned}
 \mu\{x:\xi(xg)\ne\xi(x)\}&<\eta &&(g\in D),\\
 \nn{K(\ind_B\ind_{\{\xi=s\}})-p_s K\ind_B}_2&<\eta
                                        &&(B\in\mathcal P,\ \text{all }s).
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Choose asymptotically invariant sets $B_n$ with $\mu(B_n)\to b\in(0,1)$.
Their indicators converge weakly to $b$ in $L^2$, since any weak limit
is invariant and its integral is $b$. For each fixed atom $B$, the functions
$\ind_B(\ind_{B_n}-b)$ therefore tend weakly to zero in $L^2$. Their images
under $K$ tend strongly to zero, giving the second estimate for the binary
label $\ind_{B_n}$ and both symbols. Independence can be made exact by adding or
removing subsets inside each atom to obtain proportion $b$. The total
changed measure tends to zero, so both errors can be arbitrarily small.

For an arbitrary law, first select a word length $m$ such that
$\max(b,1-b)^m$ is sufficiently small. Assign binary words of this length
to the desired symbols in consecutive groups, with each group probability
differing from its target by at most twice the largest word probability.
Construct the bits successively, adjoining all earlier bits to the
partition before selecting the next one. This gives the exact product law.
If the bit errors are at most $\zeta$, the invariance error for the word
is at most $m\zeta$. Iterating the second inequality gives error at most
$m\zeta$ per word, hence at most $2^m m\zeta$ per group. Finally correct
the probabilities within each original atom. Writing $p'_s$ for the group probabilities and $S$ for the number of symbols,
we need only move the excesses to the deficits within each atom. The total changed
mass is $\frac12\sum_s|p_s-p'_s|\le S\max(b,1-b)^m$.
A change of mass
$\epsilon$ costs at most $2\epsilon$ in the first estimate and
$\nn K_{2\to2}\sqrt\epsilon$ for a fixed indicator in the second.
The difference between group and target probabilities contributes at most
their difference times $\nn K_{2\to2}$. Taking $\zeta$ small after $m$
proves the lemma.
\end{proof}

\subsection{A compact limit suffices for divergence}

\begin{proposition}\label{compact}
Let an ergodic action on a nonatomic space fail to be strongly ergodic. Fix
$0<a<1$ and countably many sequences of averages with finitely supported
probabilities. Suppose each sequence has a subsequence converging strongly
on $L^2$ to a compact operator, which may depend on the sequence. For generic
$E\in\mathcal A_a$, every one of these sequences applied to $\ind_E$ has
infinite quadratic variation on a common conull set.
\end{proposition}

\begin{proof}
It suffices to prove density for one sequence. Work on the indicated subsequence
$(A_n)$ with strong limit $K$, so $K1=1$ and $\nn K_{2\to2}\le1$.
Fix $E_0\in\mathcal A_a$, a radius $r>0$, a height $H>0$ and an error
$0<\delta<1$. Choose $0<\lambda<\min(1,r)$ and
$0<c<\min(a,1-a)/2$. By Lemma~\ref{mart} we can take independent finite
labels $\xi_1,\ldots,\xi_L$ and a function $\phi$ of these labels with
values in $[0,1]$ and mean $a$ such that
\begin{equation}\label{finitephi}
 \Prob\{V^2(\phi_j:0\le j\le L)>(H+2)/\lambda\}>1-\delta/2,
 \quad
 \phi_j=\E(\phi\mid\xi_{j+1},\ldots,\xi_L).
\end{equation}
Indeed take
$\phi=a+c(\sin(\sum \xi_k)-\E\sin(\sum\xi_k))$.

Introduce a further independent finite label $\xi_0=(C,R)$.
Here $C$ is Bernoulli of parameter $\lambda$, and $R$ is independent of
$C$ and satisfies $\Prob(R\le t)=t$ for every value of $\phi$.
Such an $R$ is obtained by rounding a uniform variable up to the next
member of the finite range augmented by 1. On the product of the original
space and this finite model set
$$
          F=(1-C)\ind_{E_0}+C\ind_{\{R\le\phi\}} .
$$
This indicator has mean $a$ and differs from $\ind_{E_0}$ on a set of
measure at most $\lambda$.

Let $M$ be twice the product of all alphabet sizes. Fix $\eta>0$ with
$$
2(L+1)(M^2(L+2)+L)\eta<\delta/2.
$$
We now realize the same joint law of the labels and $\ind_{E_0}$ on $X$.
Apply Lemma~\ref{simulation} successively for $j=0,\ldots,L$, starting
with the partition generated by $E_0$, and enlarging the partition by
each new label. After choosing $\xi_j$, choose $n_j>n_{j-1}$ so far
out that
$$
             \nn{(A_{n_j}-K)\ind_B}_2<\eta
$$
for every atom of the enlarged partition. There is no previous index
at $j=0$. In all subsequent applications of the lemma include in $D$ the
supports of the probabilities already selected. Thus every later label
changes under any of these group elements on a set of measure below $\eta$.
This realizes $F$ as $\ind_E$ for some $E\in\mathcal A_a$ at distance
at most $\lambda$ from $E_0$.

Write $p_i(s)$ for the law of label $\xi_i$. Every current atom at stage $j$ is
$B=B_{-1}\cap\bigcap_{i=0}^j\{\xi_i=s_i\}$ with $B_{-1}$ equal to $E_0$ or
its complement. Since the probabilities are at most one, telescoping \eqref{sim}
from $j$ down to $0$ gives
$$
\left\| A_{n_j}\ind_B-
\left(\prod_{i=0}^j p_i(s_i)\right) K\ind_{B_{-1}}\right\|_2
\le\eta+(j+1)\eta .
$$
For a fixed future word $w$ of length $L-j$, let $F_w$ be $F$ with these
later labels fixed at $w$. It is a sum of at most $M$ such atom indicators.
Summing with the product probabilities first averages out $(C,R)$ and then
$\xi_1,\ldots,\xi_j$. Since $K1=1$, we obtain
$$
 \nn{A_{n_j}F_w-
       \left((1-\lambda)K\ind_{E_0}+\lambda\phi_j(w)\right)}_2
                         \le M(j+2)\eta .
$$
Substituting
the actual future word at $x$ costs at most a further factor $M$ in
$L^1$, by summing the errors over possible words. Replacing the future
word at $x$ by that at $xg$ inside the average costs at most $L\eta$ in
$L^1$ by the first estimate of \eqref{sim} and the unit mass of the
weights. Consequently
$$
 \nn{A_{n_j}\ind_E-
          (1-\lambda)K\ind_{E_0}-\lambda\phi_j}_1
                           \le (M^2(L+2)+L)\eta .
$$
The term $(1-\lambda)K\ind_{E_0}$ is independent of $j$.
By \eqref{perturb} the $L^1$ norm of the variation of the errors is
at most twice the sum of these bounds, below $\delta/2$ by our choice of $\eta$. The variation of the errors
is at most one except on a set of measure below $\delta/2$. By \eqref{finitephi}
and the exact label law, the variation of the model exceeds $H+2$ except on
another set of measure below $\delta/2$. This proves density. The countable
intersection argument of Section~\ref{sec:free} proves the proposition.
\end{proof}

A mean ergodic sequence has rank-one limit $\Pi$. Under failure of strong
ergodicity, Proposition~\ref{compact} makes the family in (iii) a subset
of the complement of a dense $G_\delta$, hence meager. This proves (iii)
implies (i) and finishes Theorem~\ref{strong}.

\section{Exceptional phases}\label{sec:phase}
\subsection{A common set of phases}

Let $P,Q$ be nonconstant integer-valued polynomials and write
\begin{equation}\label{phase}
        M_N^\theta f(x)=\frac1N\sum_{n=1}^N
                        e(\theta Q(n))f(T^{P(n)}x),\quad\theta\in\T .
\end{equation}
Here and below the dependence on $P,Q$ is suppressed. When several phases are
considered simultaneously, we fix a measurable representative of the indicator.
Changing it on a null set can affect only a null set of orbits.

\begin{theorem}\label{phasevar}
In Theorem~\ref{poly} assume $\mathcal I$ is nonempty. For generic
$E\in\mathcal A_a$ there are a conull set $X_0$ and a dense $G_\delta$
set $\Theta\subset\T$ of Hausdorff dimension zero such that
$$
        V^2(M_N^\theta\ind_E(x):N\in I)=\infty
$$
for every $(x,\theta)\in X_0\times\Theta$, every $P,Q$ as above and every
$I\in\mathcal I$. For each fixed $x\in X_0$, the union of all the
corresponding sets of phases of infinite quadratic variation has
Hausdorff dimension zero.
\end{theorem}

First we construct the product set, leaving the upper bound on dimension
to the next subsection. Fix $P,Q$ and choose a prime $l>\deg P$ avoiding
all denominators of their coefficients and the numerator of the leading
coefficient of $P$. For any $\theta=a/l$ there is a $b$ modulo $l$ for
which
\begin{equation}\label{gauss}
          \frac1l\sum_{n=1}^l e((aQ(n)+bP(n))/l)\ne0 .
\end{equation}
Indeed, each nonempty fiber of $P$ modulo $l$ has fewer than $l$ elements.
A sum of a positive number of $l$th roots of unity with fewer than $l$
terms cannot vanish. Otherwise the polynomial of their multiplicities
would be divisible by $1+z+\cdots+z^{l-1}$, forcing its value at one
to be divisible by $l$. Sum first on the fibers and apply finite Fourier
inversion to get \eqref{gauss}. Both polynomial sequences are periodic
modulo $l$ since their denominators are invertible there.

For the weights $\nu_N(t)=N^{-1}\sum_{n\le N,\ P(n)=t}e(\theta Q(n))$,
the $\ell^1$ norm is at most one and the largest atom has modulus at most
$\deg(P)/N$. The representation $t\mapsto e(bt/l)$ gives \eqref{rep}
along every $I$, by \eqref{gauss}. Such phases are dense. Apply
Theorem~\ref{amen} to these countably many phases, polynomials and
sets of lengths. Fix an indicator in the resulting generic class.

For the moment keep one triple $P,Q,I$ and enumerate its dense phases
as $\theta_i$, $i\ge1$. For each $m,i\ge1$ choose a finite initial segment
of $I$ on which variation at $\theta_i$ exceeds $m+1$ except on a set
of measure below $2^{-m-i}$. By \eqref{perturb} and boundedness of the
indicator, the finite variation has a Lipschitz constant in $\theta$
independent of $x$. Thus there is an open arc $U_{m,i}$ about $\theta_i$
on which the same good points have variation larger than $m$.
By Borel--Cantelli, on a conull set all but finitely many pairs $(m,i)$
are good. Hence at every such point divergence holds simultaneously on
$$
                     \bigcap_m\bigcup_i U_{m,i}.
$$
This set is a dense $G_\delta$. Intersecting both the conull sets and
the dense $G_\delta$ sets over the countably many triples gives the
desired common sets.

\subsection{An upper bound independent of the dynamics}

The dimension estimate uses the large values of polynomial exponential sums.
For the corresponding problem with a full vector of coefficients, see
Chen and Shparlinski \cite{CS}. Here there is a single phase parameter and
the coefficients of the sum can be arbitrary bounded numbers. We give a
self-contained argument, beginning with the approximation fact used also in
Section~\ref{sec:product}.

\begin{lemma}\label{weyl}
Let $R$ be a real polynomial of degree $d\ge1$ with leading
coefficient $\alpha$. If
$$
            \left|N^{-1}\sum_{n=1}^N e(R(n))\right|>\eta,
                            \quad 0<\eta<1/2 ,
$$
then there is a positive integer $q$ with
\begin{equation}\label{inverse}
          q\le C_d\eta^{-C_d},\quad
           \nn{q\alpha}_{\T}\le C_d\eta^{-C_d}N^{-d},
\end{equation}
where the norm denotes distance to the nearest integer.

\end{lemma}

\begin{proof}
First note that if at least $\delta N$ integers
$1\le h\le N$ satisfy $\nn{h\beta}_{\T}\le u$ with $u\le\delta/100$
and $N\ge100\delta^{-2}$, then some $1\le v\le2/\delta$ satisfies
$\nn{v\beta}_{\T}\le 8vu/(\delta N)$. Take a closest pair of these
integers and use their difference $v$. Since
$(\delta N-1)v\le N-1$ we have $v\le2/\delta$. Write $\tau=\nn{v\beta}_{\T}
\le2u$, assuming $\tau>0$. In each residue class modulo $v$ of length
$L$ we have a progression of step $\tau$ up to sign, with at most
$(L\tau+2)(2u/\tau+1)$ points within $u$ of an integer. Summing gives
$\delta N\le4uN+4vu/\tau+2v$, as needed.

The geometric series proves \eqref{inverse} for $d=1$. For higher
degrees, expanding the squared modulus gives at least $c\eta^2N$ shifts
$0<h<N$ for which
$$
       \left|\sum_{n=1}^{N-h} e(R(n+h)-R(n))\right|\ge c\eta^2N .
$$
Indeed the sum of the moduli over positive shifts is at least
$(\eta^2 N^2-N)/2$, and each term is at most $N$. Here we may assume
$N$ exceeds any fixed power of $1/\eta$ required in this induction step,
with a constant depending on $d$. Smaller $N$ are covered by $q=1$
after enlarging $C_d$. Each selected shift satisfies $N-h\ge c\eta^2 N$.
Apply induction to the differences and retain a common denominator
$q_0$ by pigeonholing. We obtain at least $\delta N$ shifts with
$\nn{h q_0 d\alpha}_{\T}\le u$, where $q_0,\delta^{-1}$ and
$uN^{d-1}$ are bounded by fixed powers of $1/\eta$ times constants
depending only on $d$. Our size assumption on $N$ allows the preceding
observation. With $\beta=q_0d\alpha$ the observation gives $q=vq_0d$
and $\|q\alpha\|_\T\le8vu/(\delta N)$. This proves \eqref{inverse}.
\end{proof}

Write $d=\deg Q$ and denote its leading coefficient by $a_d\ne0$.
By \eqref{inverse}, for $0<\eta<1/2$ the set of $\theta$ with
$|N^{-1}\sum_{n\le N}e(\theta Q(n))|>\eta$ has measure at most
$C_Q\eta^{-C_Q}N^{-d}$. Indeed for each possible $q$ one solves
$\nn{q a_d\theta}_{\T}\le C_d\eta^{-C_d}N^{-d}$ on $[0,1)$. With $u=C_d\eta^{-C_d}N^{-d}$,
the measure for a given $q$ is at most $C(1+|a_d|^{-1})u$ by counting
the integers in the image interval enlarged by $u$ at both ends when
$u<1/2$. For larger $u$ the trivial bound suffices. Sum over $q$. Integrating the level set estimate with a sufficiently
large even moment and expanding that moment gives, for any $|c_n|\le1$,
\begin{equation}\label{moment}
 \int_{\T}\left|\frac1N\sum_{n\le N} c_n e(\theta Q(n))\right|^{2s}
    d\theta
 \le \int_{\T}\left|\frac1N\sum_{n\le N}e(\theta Q(n))\right|^{2s}
    d\theta\lesssim_Q N^{-d}.
\end{equation}
Indeed $Q(n)$ is integral, so only equal sums of $s$ frequencies on each
side survive the expansion, and each coefficient product has modulus
at most one. Take $2s>C_Q$, using the level at $1/4$ for larger values.

Fix $x$, take $c_n=\ind_E(T^{P(n)}x)$ and let $D=2^j$. For
$D\le N\le2D$ the means change by at most $2/D$ in a single step and
have derivative in $\theta$ bounded by $C_QD^d$. Set $u=D^{-\epsilon}$
with $0<\epsilon<1$. A grid in $N$ of at most $C/u$ points therefore
detects every value of modulus larger than $u$ with threshold $u/2$.
For each grid point subdivide $\T$ into intervals of lengths comparable
to $c_Q u D^{-d}$, with $c_Q$ small enough that a hit at $u/2$ forces
modulus at least $u/4$ throughout the interval. By \eqref{moment} at
most $C_Q u^{-2s-1}$ intervals are hit for each grid point.
The limsup over $j$ thus has Hausdorff dimension at most
$(2s+2)\epsilon/(d+\epsilon)$, since for larger $\sigma$ the sum of the
$\sigma$th powers of the diameters is bounded by a constant times
$\sum_{j\ge1} 2^{j((2s+2)\epsilon-\sigma(d+\epsilon))}<\infty$. Intersecting these limsup sets over $\epsilon=1/k$, $k\ge2$,
gives a set of dimension zero. Outside it the means have modulus
$O_\theta(N^{-\epsilon})$ for some $\epsilon>0$.

This decay implies finite variation of every order $r>1$. Inside a dyadic
block the sum of $r$th powers of increments for any partition is at most
the total variation on the block, bounded by two, times
$O_{\theta,r}(D^{-(r-1)\epsilon})$. For jumps between blocks charge
the two endpoint values to their respective blocks, each block receiving
at most two charges. Both bounds are summable over dyadic $D$. Countable
union over $P,Q,I$ preserves dimension zero. This proves the last
assertion of Theorem~\ref{phasevar} and, by fixing any $x\in X_0$, the
dimension bound for the common set $\Theta$.

In particular, infinite quadratic variation here is consistent with
convergence of the averages. At a rational phase the weight is periodic,
so almost everywhere convergence follows by splitting into residue
classes and applying the polynomial pointwise theorem~\cite[Theorem~1]{Bo}.
Indeed, if $D$ is a common denominator for $P,Q$ and $\theta$ has denominator
$b$, the step $bD$ makes $Q(n+bD)-Q(n)$ a multiple of $b$. For each
residue $t$, the polynomial $P(t+bDm)$ has integer coefficients in $m$
by the binomial formula and the integrality of $P(t)$.

\medskip
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.

\end{document}